\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\usepackage{booktabs}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}

\newcommand{\LL}{\mathcal L}
\newcommand{\RR}{\mathcal R}
\newcommand{\ee}{\mathbf e}
\newcommand{\Fc}{\mathcal F}
\newcommand{\Nf}{\mathcal I}
\newcommand{\Sym}{\mathfrak S}
\title{Minimality and Full Positivity in the Symmetric Group Algebra}
\author{Yifeng Zhang\\
School of Mathematical Sciences\\
South China Normal University\\
{\tt calvinz314159@gmail.com}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
The specialized Kazhdan--Lusztig basis of the symmetric group algebra has nonnegative structure constants.
Pylyavskyy's notion of a positive basis instead requires nonnegativity for multiplication on either side by the shifted simple generators, together with triangularity and descent normalization.
We give an independent counterexample to his Minimality Conjecture~6.2 on twelve letters and disprove his Full Positivity Conjecture~6.3 in every symmetric group on at least sixteen letters, in the second case even when all coordinates in the Kazhdan--Lusztig basis are nonnegative.
We answer his Question~6.4 affirmatively in every rank by proving that a positive basis is the Kazhdan--Lusztig basis if either its left or its right graph is bipartite.
\end{abstract}

\section{Introduction}

Pylyavskyy's work on positive bases of the symmetric group algebra \cite{Pyl} asks how far positivity for the simple generators constrains the whole algebra.  A basis is \emph{positive} if it is length-unitriangular in the permutation basis, has simple-descent coefficients at least one, and gives nonnegative matrices for multiplication on either side by every $1+s$, with $s$ simple.  It is \emph{fully positive} if all products of basis elements have nonnegative coordinates in the basis itself.  The left and right graphs record the nonzero off-diagonal entries of the respective generator matrices; for bipartiteness we ignore the orientations.  Pylyavskyy's Minimality Conjecture~6.2 asserts that all positive bases have nonnegative coordinates in the specialized Kazhdan--Lusztig (KL) basis, and his Full Positivity Conjecture~6.3 asserts that every positive basis is fully positive.  His Question~6.4 asks whether a bipartite left graph alone forces a positive basis to be the KL basis.  He proves uniqueness through seven letters and classifies the positive bases on eight letters, where both conjectures hold and either graph suffices.  We disprove both conjectures and give an affirmative answer to the one-sided question.

Kazhdan and Lusztig introduced a distinguished basis for the Hecke algebra of a Coxeter group in \cite{KL}, and identified its coefficient polynomials geometrically in \cite{KLgeometry}.  The positive multiplication of this basis is a consequence of the Hodge theory of Soergel bimodules \cite{EW}.  In finite type~A, the Robinson--Schensted correspondence relates the cell structure to standard Young tableaux \cite{Ariki,Fulton,GeckMurphy,Stanley}; Haiman's work relates the same basis to immanants \cite{Haiman}.  Closely related coefficient and character questions include monotonicity in Bruhat order \cite{BradenMac,Plaza} and positivity for monomial immanants \cite{McNulty,McNultyData}.  The latter is a different positivity problem from signs of structure constants in the algebra itself.  Related work on Hecke-algebra structure constants includes Tang's preprint on the sharp degree bound \cite{TangSharp}; degree bounds in the generic Hecke algebra are not the sign assertions considered here.

Other examples of fully positive bases come from the $p$-canonical bases \cite{JW,JensenCell}; their cells need not all be the ordinary ones, as examples in type~A illustrate \cite{LaniniMcN}.  Goertzen and Williamson study the recovery of canonical bases by optimization subject to positivity, both for the algebra and for modules \cite{GW}.  Bipartiteness also appears among Stembridge's admissibility conditions \cite{Stembridge}, while the type-A results of Nguyen and Chmutov \cite{Nguyen,Chmutov} concern cells and molecules of Hecke-module graphs.  Here the graphs belong to the whole specialized group algebra and include arrows between cells.

Le \cite{LeMinimality} also gives a counterexample to Conjecture~6.2, on ten letters, by modifying a single element of the specialized $2$-canonical basis.  Our construction is independent of Le's: we start with the ordinary KL basis on twelve letters, change one basis vector, and verify positivity using the ordinary KL multiplication rule and explicit KL polynomial identities.  Thus the example on twelve letters is an alternative construction, not a claim about the smallest rank in which minimality fails.

The counterexample to full positivity still has nonnegative KL coordinates: even imposing the conclusion of the minimality conjecture does not force full positivity.  Write $\Sym_n$ for the symmetric group on $n$ letters and $C_w$ for its specialized KL basis element indexed by $w$.

\begin{theorem}\label{main}
Let $(A_w)_{w\in\Sym_n}$ denote a positive basis of $\mathbb R[\Sym_n]$.
\begin{enumerate}
\item \textbf{Counterexample to Conjecture~6.2 (minimality).}
For $n=12$ there exists such a basis in which the coefficient of $C_v$ in $A_w$ is $-1$
for some $v$ strictly below $w$ in Bruhat order.
\item \textbf{Counterexamples to Conjecture~6.3 (full positivity).}
For every $n\ge16$ and $0<\theta<1$ there exists such a basis in which every $A_w$
is a nonnegative combination of the $C_v$, yet the coefficient of one basis element
in a product of two basis elements is $-\theta(1-\theta)$.
\item \textbf{Affirmative answer to Question~6.4 (one-sided bipartiteness).}
For every $n$, if the left graph or the right graph of a positive basis is bipartite, then the basis is the KL basis.
\end{enumerate}
\end{theorem}

These results do not settle Pylyavskyy's Monotonicity Conjecture~6.1, which concerns coefficients in the permutation basis.

Section~\ref{prelim} fixes conventions and recalls the requisite facts about Bruhat order, Hecke algebras, tableaux and star operations.
Section~\ref{minimal} gives the counterexample to Conjecture~6.2 by changing only one KL basis vector.
Section~\ref{full} disproves Conjecture~6.3 by coupling two type-A parabolic factors, and Section~\ref{rigid} answers Question~6.4 by showing that bipartiteness on either side forces the parity condition on the other.

\section*{AI disclosure}

During the preparation of this work, OpenAI ChatGPT and Codex were used to assist with literature searches, proof drafting and revision, the development of computational checks, and manuscript preparation.
The computational methods and their verification records are identified in the text and the accompanying archive.
The author is responsible for the content of the submitted manuscript.

\section{Preliminaries}\label{prelim}

Write $s_i=(i,i+1)$, $b_s=1+s$, and use composition from right to left.
Thus $ws_i$ interchanges positions and $s_iw$ interchanges values.
The length $\ell$ counts inversions, $\le$ denotes Bruhat order, $e$ is the
identity, and $w_0$ is the longest permutation. The sets $D_L(w)$ and
$D_R(w)$ consist of the simple reflections decreasing length on the indicated
side. For a specified basis element $B$, the notation $[B]X$ means its
coordinate in $X$. Write $C_w$ for the Kazhdan--Lusztig (KL) basis element specialized at parameter one, in the convention given below.

We use exactly the following conditions on a real basis $A$ of $\R[\Sym_n]$
from \cite{Pyl}.
\begin{itemize}
\item[(U)] $A_w=w+\sum_{\ell(x)<\ell(w)}a_{x,w}x$.
\item[(C)] $a_{sw,w}\ge1$ if $sw<w$, and $a_{ws,w}\ge1$ if $ws<w$.
\item[(G)] Left and right multiplication by every $b_s$ have entrywise
nonnegative matrices in $A$.
\end{itemize}
Call such a basis positive. The basis is \emph{fully positive} if each product $A_xA_y$ has nonnegative coefficients in that basis. A coordinatewise comparison with the KL basis always uses coordinates in $\{C_w\}$, not the permutation basis. Its left graph has an edge $w\to z$, $w\ne z$,
if $[A_z]b_sA_w>0$ for some $s$. The right graph is defined by right multiplication. Bipartiteness refers to the underlying undirected graph.

We recall the classical inputs used below. We use the subword and
sorted-prefix tests for Bruhat order, the lifting property and the word
property for reduced expressions \cite{BB}. In the sorted-prefix test,
$x\le y$ means that for each prefix length the increasing rearrangement
of the prefix of $x$ is componentwise at most that for $y$.

Use a formal variable $t$, $q=t^{-2}$, and the normalized Hecke basis
$H_x$ with $H_s^2=1+(t^{-1}-t)H_s$. Write $\ell$ for Coxeter length. The free algebra module with basis $H_x$ is the normalized Hecke algebra, with $H_xH_y=H_{xy}$ whenever lengths add. The bar involution sends $t$ to
$t^{-1}$ and $H_s$ to $H_s^{-1}$. Thus $\underline H_s=H_s+t$ is
bar invariant. The KL characterization \cite{KL} is
\[
 \overline{\underline H_z}=\underline H_z,\qquad
 \underline H_z=H_z+\sum_{x<z}t^{\ell(z)-\ell(x)}
             P_{x,z}(t^{-2}) H_x ,
\]
where each lower coefficient belongs to $t\mathbb Z[t]$.
At $t=1$ this gives $C_z$.

With $P_{x,y}(q)$ the KL polynomial, we have
$C_y=\sum_{x\le y}P_{x,y}(1)x$. For $x<y$ its degree is at most
$(\ell(y)-\ell(x)-1)/2$, its constant term is one, and
$\mu(x,y)$ denotes the coefficient at that bound, taken as zero if
the exponent is not integral or $x\not<y$. The KL generator formula
and the positivity theorem \cite{KL,EW} give
\begin{equation}\label{kl}
 C_y b_s=\begin{cases}
 2C_y,&ys<y,\\
 C_{ys}+\displaystyle\sum_{x<y,\ xs<x}\mu(x,y)C_x,&ys>y,
 \end{cases}
 \qquad \mu(x,y)\ge0.
\end{equation}
We use its left version as well. All off-diagonal terms reverse length
parity. We need only these classical KL facts and the bar characterization
above. In particular none of the proposed positive-basis
conjectures is an input.

A parabolic subgroup is generated by a subset of the simple reflections. We use the minimal-length coset representatives, for which lengths add on multiplication by the parabolic factor; these facts follow from the usual parabolic decomposition \cite{BB}. The normalized Hecke basis and the KL basis restrict to standard parabolic subgroups, as follows from the bar characterization. In particular, for parabolics on disjoint consecutive blocks, the KL elements are the tensor products under the block-diagonal inclusion.

We use the classical Robinson--Schensted correspondence $w\leftrightarrow
(P(w),Q(w))$ and the Knuth and Schensted theorems \cite{Ariki,Fulton,Stanley}.
Here $P$ is the row insertion tableau and $Q$ records the new boxes.
Inversion exchanges the tableaux. Right descents are the descents of $Q$,
and left descents those of $P$, with $i$ a descent when $i+1$ is in a
lower row. A right star is the replacement on three consecutive positions
of relative orders
\[
 213\longleftrightarrow231,\qquad 132\longleftrightarrow312 .
\]
Left stars apply this operation to the inverse. Right stars connect the
permutations with a given $P$, and act on $Q$ by elementary dual equivalence.
Left stars have the opposite roles; these moves are the elementary dual equivalences of \cite{Assaf}. The tableau operation on three labels
depends only on those labels, so it restricts to initial subtableaux.
The number of rows is the longest decreasing subsequence length.

We will also use the following two-sided criterion: if both graphs of a positive basis are bipartite, then the basis is the KL basis \cite[Theorem~4.1]{Pyl}. In Section~\ref{rigid} the new step is to deduce the second bipartiteness from the first. Thus the argument is not circular.

We first give the elementary facts about positive bases used in the proofs below. They also explain the descent and star arguments
in \cite[Sections 2--3]{Pyl}.

\begin{lemma}\label{fixed}
In a positive basis, $b_s A_y=2A_y$ if $sy<y$. Otherwise
$b_s A_y=A_{sy}+\sum_z m_z A_z$, where the remaining terms satisfy
$\ell(z)\le\ell(y)$ and all terms have left descent $s$.
An arbitrary right generator preserves the span of the basis vectors
with left descent $s$. The assertions also hold with sides reversed.
\end{lemma}
\begin{proof}
Let $M$ be the left matrix for $b_s$. If $sy<y$, its diagonal entry
$d$ at $y$ is $1+a_{sy,y}\ge2$ by triangularity. From $M^2=2M$ and
$M\ge0$ one gets $d^2\le2d$, so $d=2$. The nonnegative vector
$(M-2I)\ee_y$ is killed by $M$. No column of $M$ vanishes, since at
an ascent the longest term is $sy$ with coefficient one. Hence the
vector is zero. There are $n!/2$ descent vectors, so these span the
whole $s$-fixed space, which is stable under right multiplication.
This proves all claims by (U). In particular $A_e=e$ and $A_s=b_s$.
\end{proof}

\begin{lemma}\label{stars}
For adjacent $s,t$ let $V_s,V_t$ be the left fixed spaces, and put
$V_{st}=V_s\cap V_t$. In their coordinate quotient bases the map
\[
 b_t: V_s/V_{st}\longrightarrow V_t/V_{st}
\]
is the left star permutation. The right counterpart holds as well.
\end{lemma}
\begin{proof}
The map is well defined and its inverse is induced by $b_s$.
Indeed $b_s b_t b_s-b_s=\sum_{x\in\langle s,t\rangle}x$, whose image
is in $V_{st}$, and every vector of $V_s$ lies in the image of $b_s$.
The same identity holds with $s,t$ exchanged. Both quotient matrices
are nonnegative by Lemma~\ref{fixed}. An invertible nonnegative matrix
with nonnegative inverse permutes the extreme rays of the nonnegative
orthant. For each of the two Knuth pairs on a triple the move from
the shorter element to the longer one is the leading term of the
appropriate generator, of coefficient one, and survives the quotient.
The inverse gives the reverse move. This proves the assertion for all
four patterns in the two domains.
\end{proof}

\begin{example}
On two letters the positive basis is $A_e=e$, $A_{s_1}=1+s_1$. In this order the left and right generator matrices coincide with
\[
  \begin{pmatrix}0&0\\1&2\end{pmatrix}.
\]
The only off-diagonal arrow is $e\to s_1$, so the two graphs are bipartite.
\end{example}

\section{A negative KL coordinate on twelve letters}\label{minimal}
Define, in ordinary one-line notation,
\begin{align*}
 v&=(3,2,1,9,8,7,6,5,4,12,11,10),\\
 w&=(7,8,9,10,11,12,1,2,3,4,5,6),\\
 U&=\{s_3v,vs_3,s_9v,vs_9\},\qquad Y=\{s_6w,ws_6\}.
\end{align*}
Both $v$ and $w$ are involutions. The lengths of $v,u,y,w$ for $u\in U$,
$y\in Y$ are $21,22,35,36$, respectively. The four elements of $U$ are
distinct. On both sides the descent set of $w$ is $\{s_6\}$, that of $v$
omits exactly $s_3,s_9$, and each $u\in U$ has descent $s_6$ on both sides.

\begin{lemma}\label{numbers}
The entries required below are $\mu(v,w)=23$ and $\mu(u,y)=5$
for all $u\in U$, $y\in Y$.
\end{lemma}
\begin{proof}
The full polynomials, in increasing order of degree, are
\begin{center}
\begin{tabular}{c|l}
pair & coefficient list \\ \hline
$(v,w)$ & $1,19,142,506,874,745,292,23$\\
$(u,y)$ & $1,13,67,149,140,49,5$
\end{tabular}
\end{center}
Apply the recursion in Section~\ref{recurrence} to the pairs $(v,w)$, $(s_3v,ws_6)$ and $(vs_3,ws_6)$. Inversion and conjugation by $w_0$ give all pairs in the second row of the table, since the latter conjugation interchanges $s_3$ and $s_9$ and fixes $s_6,v,w$. The exponents required by \eqref{kl} are $7$ and $6$.
\end{proof}

\begin{proposition}\label{one}
For $0\le c_u\le5$ and $0\le h\le2\min_{u\in U}c_u$, set
\begin{equation}\label{perturb}
 A_w=C_w-h C_v+\sum_{u\in U}c_u C_u,\qquad A_x=C_x\quad(x\ne w).
\end{equation}
This is a positive basis.
\end{proposition}
\begin{proof}
All changes drop length by at least fourteen. This gives (U) and (C).
We first locate every appearance of $C_w$ in a generator column indexed
by $x\ne w$. On the left the label must be $s_6$ by \eqref{kl}.
If $b_{s_6}C_x$ contains $C_w$, then $D_R(x)\subseteq D_R(w)$.
Indeed, for any $t\in D_R(x)$ the product is fixed by right multiplication
by $t$. The fixed space has basis the $C_z$ with $t\in D_R(z)$, by
\eqref{kl} and its dimension $12!/2$.
Consequently the first six and the last six positions of $x$ are each
increasing. Thus $\ell(x)\le36$, excluding the lower-term alternative
$w<x$ in \eqref{kl}. Only $x=s_6w$ remains, with coefficient one.
On the right only $x=ws_6$ remains, by inversion.

For either incoming column the replacement
$C_w=A_w+hC_v-\sum c_u C_u$ uses at most five units of each $C_u$.
Lemma~\ref{numbers} supplies exactly five, since every $u$ has the
appropriate descent. This verifies all unchanged source columns.

Now multiply \eqref{perturb} on the left. For $s=s_6$ the result is
$2A_w$. For $s\ne s_6$ no $C_w$ occurs, since every output has left
descent $s$. If $s\notin\{s_3,s_6,s_9\}$, the only subtraction is
$2hC_v$, while $b_s C_w$ contributes $23C_v$ and $2h\le20$.
If $s=s_3$ or $s_9$, then $b_s C_v=C_{sv}$. Indeed, $v$ is longest
in the subgroup with block sizes $3,6,3$, so no element below $v$ has
left descent $s$. The subtraction $hC_{sv}$ is covered by
$c_{sv} b_s C_{sv}=2c_{sv} C_{sv}$. The right calculation uses $vs$
in place of $sv$ and the identical bounds. Every column on both sides
has now been checked.
\end{proof}

\begin{example}
Taking $h=c_u=1$ for every $u\in U$ gives $[C_v]A_w=-1$, proving Theorem~\ref{main}(1). There is also an immediate comparison of cones: the nonnegative span of the $A_x$ is not contained in that of the $C_x$, since $A_w$ has this negative coordinate. Conversely, $C_w=A_w+A_v-\sum_{u\in U}A_u$, so the nonnegative span of the $C_x$ is not contained in that of the $A_x$ either.
\end{example}

\section{A product with a negative coefficient}\label{full}

\subsection{A positive family obtained from reduced words}

Let $\Fc$ be the set of $321$-avoiding permutations and
$\Nf=\operatorname{span}\{C_x:x\notin\Fc\}$. We give the required
quotient argument explicitly.

\begin{lemma}\label{kernel}
$\Nf$ is a two-sided ideal.
\end{lemma}
\begin{proof}
Act on $(\R^2)^{\otimes n}$ by permuting the tensor positions and
multiplying by the sign of the permutation. The subgroup sum on three
successive positions acts by zero, since it antisymmetrizes three
vectors in dimension two. Thus an element fixed on the right by two
adjacent generators acts by zero. If $C_x$ acts by zero, so does the
KL element of any right star partner: by Lemma~\ref{stars} the difference
from $C_x b_t$ belongs to the simultaneous fixed space. The left
argument is identical.

Each shape with at least three rows has a standard tableau with $1,2,3$
down its first column. For $x\notin\Fc$, right stars can take $Q(x)$
to such a tableau, producing two adjacent right descents. Hence all
$C_x$ in $\Nf$ act by zero.

Conversely, the operators of the permutations in $\Fc$ are independent.
For $x\in\Fc$, color position $i$ by the length of the longest decreasing
subsequence ending there. These colors are $1$ or $2$, and the images of
positions of either color increase. In the tensor word of these colors,
consider the matrix entry to its image word under $x$ (ignoring the sign).
Among all permutations sending the input to that output, $x$ is uniquely
shortest. Indeed any other assignment has an inversion within some color,
whose exchange shortens it without changing the output. In a proposed
linear relation choose a longest permutation with nonzero coefficient.
Its entry thus isolates that coefficient up to sign. The kernel has
dimension at most $n!-|\Fc|$, proving the claim.
\end{proof}

For $x\in\Fc$, put $D_x=b_{i_1}\cdots b_{i_m}$ for a reduced expression
$x=s_{i_1}\cdots s_{i_m}$, with $b_i=b_{s_i}$. We recall briefly why
the product is unambiguous. In a reduced adjacent-swap construction
from the identity each crossing adds an inversion of values which
persists to the end. A braid on three letters would reverse three
values, impossible for $x\in\Fc$. Conversely, if a decreasing triple
exists, choose one of smallest span of positions. If the first two
positions have a gap, the entry just after the first must be smaller
than the first, or it would shorten the span. Swapping these neighbors
decreases length and keeps a decreasing triple. For a gap before the
last position use the symmetric argument with the entry just before
the last. Repetition reaches a consecutive decreasing triple, where
one may remove a full braid by three length-decreasing swaps.
Thus some reduced word of any nonavoider contains a braid. By the word
property the reduced words of an avoider are connected by commutations.
These are the fully commutative elements in the sense of \cite{StemFC}; the associated quotient is the type-A Temperley--Lieb algebra in its group-algebra specialization \cite{FanGreen}.

\begin{lemma}\label{mono}
For every $x\in\Fc$, $D_x-C_x$ is a nonnegative combination of $C_y$
with $y\notin\Fc$ and $\ell(y)\le\ell(x)-2$.
\end{lemma}
\begin{proof}
The leading coordinate is one. Positivity follows from \eqref{kl}.
There is no term of length $\ell(x)-1$: until the first departure from
the leading path every step is an ascent, and a departure loses at least
two units relative to that path. It remains to show $D_x\equiv C_x$
modulo $\Nf$.

If neither $x$ nor $x^{-1}$ has a consecutive pattern $231$ or $312$,
the value $1$ must be in position one or two (otherwise the triple
ending at $1$ is $231$ or $321$). Likewise $x(1)\le2$.
Remove the initial block $1$ or $21$ and repeat. Thus $x$ is a product
of commuting distinct simple reflections, for which $D_x=C_x$ by
\eqref{kl} and the subword property.

Otherwise, up to inversion, shorten a consecutive $231$ or $312$ by
the corresponding right star, writing $x=ys$ with $\ell(y)=\ell(x)-1$.
Then $y\in\Fc$ and has a descent $t$ adjacent to $s$. Lemma~\ref{stars}
gives $C_y b_s\equiv C_x$ modulo the space with both descents, contained
in $\Nf$. Induction and Lemma~\ref{kernel} give the claim. Inversion
preserves the KL basis with indices inverted, so the left case follows.
\end{proof}

For $0\le\theta\le1$ define
\begin{equation}\label{interp}
 A_x=\begin{cases}(1-\theta)C_x+\theta D_x,&x\in\Fc,\\
 C_x,&x\notin\Fc.
 \end{cases}
\end{equation}

\begin{proposition}\label{positive}
The basis \eqref{interp} is positive in every rank, and all its KL
coordinates are nonnegative.
\end{proposition}
\begin{proof}
Lemma~\ref{mono} gives the coordinate assertion, (U) and (C).
Write $\Nf^+$ for nonnegative KL combinations in $\Nf$. This cone is
preserved by all generators on both sides by \eqref{kl} and
Lemma~\ref{kernel}.

Any product of $b_i$ can be written $2^kD_z+R$ with $z\in\Fc$ and
$R\in\Nf^+$. Indeed, unless the word is reduced and fully commutative,
commutations can expose a square or a braid. For a nonreduced word take
the first noncommutation in a reduction by the word property and deletion
of squares. For a reduced nonavoider use the first braid move on the
way to a word containing a braid, or the exposed braid itself.
Use $b_s^2=2b_s$ or
\[
 b_s b_t b_s=b_s+C_{sts}\qquad (s,t\text{ adjacent}).
\]
The terms containing $C_{sts}$ lie in $\Nf^+$, and the remaining word
has shortened.

In particular, for $x\in\Fc$ write $D_xb_s=2^kD_z+R$. Modulo $\Nf$
we have $C_x b_s\equiv2^k C_z$, by Lemma~\ref{mono}. Positivity in
\eqref{kl} then gives $C_x b_s=2^k C_z+R'$ with $R'\in\Nf^+$.
Hence $A_x b_s=2^k A_z+(1-\theta)R'+\theta R$.
On $\Nf$ the basis is unchanged, and the left argument is identical.
\end{proof}

\begin{example}
The braid replacement used in the proof is already visible in $\Sym_3$: with $s=s_1$ and $t=s_2$,
\[
 b_sb_tb_s=b_s+C_{321},qquad
 C_{321}=e+s+t+st+ts+sts.
\]
The first term survives in the fully commutative quotient and the second term belongs to its kernel.
\end{example}

\subsection{Coupling two disjoint blocks}

Use the following data in $\Sym_8$:
\[
 p=46718235,\qquad r=s_4,\qquad a=pr=46781235,
 \qquad b=14372658 .
\]
Here $p,a$ avoid $321$ and $b$ contains $4,3,2$ in decreasing order.
The lengths of $p,a,b$ are $14,15,7$, respectively. The two coordinates needed are
\begin{equation}\label{small}
 [C_b](C_p b_r)=0,\qquad [C_b]D_a=1.
\end{equation}
For the first identity, the recursion in Section~\ref{recurrence} gives $P_{b,p}=1+2q+q^2$, so the coefficient of $q^3$ in \eqref{kl} is zero. The same recursion gives the second identity, as detailed there. The pair $(b,a)$ also appears in \cite[Example~5.3]{Pyl}.

For $n\ge16$ use block sums in $\Sym_8\times\Sym_8$, fixing all remaining
letters. Write
\[
 x=p\oplus r,\quad y=r\oplus p^{-1},\quad
 u=a\oplus a^{-1},\quad z=b\oplus b^{-1}.
\]
In the group algebra of this subgroup we use tensor notation. KL elements
are tensor products there: products of the two bar-invariant triangular
elements in the commuting factors have precisely the defining KL
triangularity, since lengths add. The same holds for the monomials on
avoiders. A block sum avoids $321$ exactly when both factors do.
In particular, the single interpolation parameter in \eqref{interp}
is used once for the entire block sum.

Let $X^*$ denote linear extension of inversion. Then
\[
 A_x A_y=F\otimes F^*,\qquad
 F=(1-\theta) C_p b_r+\theta D_a .
\]
Indeed $D_p b_r=D_a$ and $D_r=C_r=b_r$. By \eqref{small},
$[C_b]F=\theta$. Also $F\equiv C_a\pmod{\Nf}$ in $\R[\Sym_8]$.
Consequently $[C_z]A_xA_y=\theta^2$, and the only avoiding KL index
in the product is $u$, with coefficient one. Converting $C_u$ to $A_u$
subtracts $\theta$ at $z$, since
$[C_z]D_u=([C_b]D_a)^2=1$. All nonavoiding indices have unchanged
basis vectors. Therefore
\[
 \boxed{[A_z]A_xA_y=\theta^2-\theta<0\qquad(0<\theta<1).}
\]
This proves Theorem~\ref{main}(2).

\begin{example}
In $\Sym_{16}$, take the block permutations $x=p\oplus s_4$ and $y=s_4\oplus p^{-1}$ defined above. At $\theta=1/2$ the coefficient of $A_{b\oplus b^{-1}}$ in $A_xA_y$ is $-1/4$. In contrast, the KL coordinate of the same index in that product is $1/4$. In fact every basis vector in \eqref{interp} has Bruhat-monotone coefficients in the permutation basis: it is a nonnegative sum of KL vectors, and the specialized KL coefficients are Bruhat-monotone \cite{BradenMac,Irving,Plaza}. This example thus separates the product-sign condition from both generator positivity and Bruhat monotonicity.
\end{example}

\section{One-sided bipartite rigidity}\label{rigid}

Here we prove Theorem~\ref{main}(3). We include details of the
parabolic and two-sided arguments to make clear exactly where the
one-sided hypothesis enters. The descent quotients, parabolic shuffles
and final deformation follow ideas of \cite{Pyl}. The crucial extra
step is the cyclic comparison below.

\subsection{A cyclic comparison of words}

Assume the left graph is bipartite. Its weak ascent edges connect every
vertex to $e$ by a path of length $\ell(w)$, by Lemma~\ref{fixed}.
Therefore every left edge reverses length parity. Let $D_s,E_t$ be the
diagonal indicators of left descent $s$ and right descent $t$. In the
$A$ basis write the two multiplication matrices, acting on columns, as
\[
 \LL_s=2D_s+O_s,\qquad \RR_t=2E_t+F_t+H_t .
\]
The nonnegative matrices $O_s,F_t$ reverse parity, and $H_t$ consists
of off-diagonal entries preserving parity. All matrices are indexed by
permutations. Write $[X,Y]=XY-YX$.

\begin{lemma}\label{cycle}
For all $s,t$ one has $[D_s,H_t]=0$.
\end{lemma}
\begin{proof}
The parity-preserving part of $[\LL_s,\RR_t]=0$ gives
\begin{equation}\label{comp}
 [F_t,O_s]=2[D_s,H_t]\ge0 .
\end{equation}
Indeed a right edge cannot lose a left descent by Lemma~\ref{fixed}.
Set $f=\ee_e$, $\lambda=\ee_{w_0}^{\mathsf T}$ and $s^*=w_0sw_0$.
We have
\[
 F_t f=O_t f,\qquad \lambda O_s=\lambda F_{s^*}.
\]
The second equality holds because the only off-diagonal predecessor
of $w_0$ for left label $s$ is $sw_0=w_0s^*$, with coefficient one,
by length triangularity. For any nonempty sequence $s_1,\ldots,s_m$,
\begin{align*}
 \lambda O_{s_1}\cdots O_{s_m}f
 &=\lambda F_{s_1^*}O_{s_2}\cdots O_{s_m}f\\
 &\ge\lambda O_{s_2}\cdots O_{s_m}F_{s_1^*}f
 =\lambda O_{s_2}\cdots O_{s_m}O_{s_1^*}f .
\end{align*}
Move the $F$ factor one position at a time, using \eqref{comp}. After
$2m$ such twisted rotations the word returns to itself. Thus every
inequality, including each intermediate one, is an equality.
Taking $s_1=t^*$ and an arbitrary word after it gives, for all
products $U,V$ of the $O$ matrices, including empty products,
\[
 \lambda U[F_t,O_s]V f=0 .
\]
For any row index $a$ choose $U$ so that the weak ascent path from $a$
to $w_0$ contributes to $(\lambda U)_a$. For any column $b$ use a
weak ascent path from $e$ to $b$ for $(Vf)_b$. Both entries are
positive. Nonnegativity in \eqref{comp} implies $[F_t,O_s]_{a,b}=0$.
This proves the lemma.
\end{proof}

We record a tableau separation argument. A standard tableau is determined
by the descent sets obtained after all possible sequences of elementary
dual equivalences, including the empty one. Indeed, by induction on size,
moves and descents on $1,\dots,n-1$ determine that subtableau. If $n$
is in two different addable rows $i<j$, the common subtableau has a
removable corner in row $j-1$. Move $n-1$ there using connectivity on
the smaller tableau. Then the descent $n-1$ separates the two possibilities.
The argument starts with the unique tableau of size one. The domains
of the next moves are determined by the present descents.

\begin{lemma}\label{transport}
If $(H_t)_{v,w}>0$, then $P(v)=P(w)$. By simultaneous left stars
the entry can be transported, with its value unchanged, to a pair
$v',w'$ with $v'(n)=w'(n)$.
\end{lemma}
\begin{proof}
Lemma~\ref{cycle} gives identical left descents. If a left star is
defined at both indices, $\RR_t$ preserves the two left fixed spaces
and their intersection and commutes with the star quotient map.
Therefore the entry on the two quotient indices is unchanged by the
simultaneous star, by Lemma~\ref{stars}. The indices remain distinct
and each changes length by one, so the entry still belongs to $H_t$.
Iterating and using tableau separation gives $P(v)=P(w)$.

Transport this common insertion tableau to the tableau of the same shape
filled by consecutive integers along rows, starting at the top. In inverse
row insertion, removing any corner of this tableau ejects the last entry
of the first row. At each step the whole preceding row is smaller than
the entry carried upward, so the rightmost position is chosen. Since
the ejected value in the first reverse step is the last letter of the
permutation, the claimed equality follows.
\end{proof}

\subsection{The diagonal blocks of a maximal parabolic subgroup}

We justify Bruhat support without assuming nonnegativity in the
permutation basis. For each $w$ choose any reduced monomial $B_w$ in
the $b_s$. Its permutation support is $[e,w]$ by the subword test.
Its $A$-coordinates are nonnegative and $[A_w]B_w=1$. Define
\[
 f_z(X)=[w_0](X B_{z^{-1}w_0}).
\]
Then $f_z(A_y)\ge0$ by (G), since only $A_{w_0}$ contains $w_0$.
On permutations $f_z(u)>0$ precisely if $u^{-1}w_0\le z^{-1}w_0$,
equivalently $z\le u$, and $f_z(z)=1$. Thus $f_z(A_z)=1$ by (U).
If $[A_z]B_w>0$, then $f_z(B_w)>0$, forcing $z\le w$.
Inverting this Bruhat-unitriangular transition shows
$\operatorname{supp}(A_w)\subseteq[e,w]$.

For $H=\Sym_{n-1}$ fixing $n$, write $d_j$ for the permutation with
last value $j$ and increasing first $n-1$ entries. Every permutation
ending in $j$ is uniquely $d_jh$, $h\in H$, and
$\ell(d_jh)=n-j+\ell(h)$. Define the linear projection
$\pi_j(d_jh)=h$ and let $\pi_j$ vanish on the other cosets. Put
\[
 A^{(j)}_h=\pi_j(A_{d_jh}).
\]
The sorted-prefix test at $n-1$ shows that $A_{d_jh}$ is supported on
last values at least $j$. Each diagonal block $A^{(j)}$ satisfies (U).
The subgroup right action preserves each coset, so its diagonal block
in $A$ is exactly the action on $A^{(j)}$.

\begin{lemma}\label{cosets}
Suppose the left-bipartite assertion holds for $\Sym_{n-1}$.
Then every $A^{(j)}$ is the KL basis of $H$.
\end{lemma}
\begin{proof}
At $j=n$ the projection is restriction to the subgroup. At $j=1$ one has
$d_1s_i=s_{i+1}d_1$ for $1\le i\le n-2$. Those left generators preserve
the last-value-one coset and its complement. Projecting the generator
expansions gives (G) on both sides at the two endpoints, since no column
of another block contributes to the last-value-one projection and the
last-value-$n$ block is invariant under its subgroup generators.
The same identities and length additivity give (C). Each endpoint
inherits left bipartiteness, as all length differences within a block
are unchanged. By induction the endpoints both equal the KL basis of $H$.

For $2\le j\le n$, left multiplication by $b_{s_{j-1}}$ on $A_{d_jh}$
has projection at $j-1$ exactly $A^{(j)}_h$, since $s_{j-1}d_j=d_{j-1}$
and larger last values cannot contribute. The product is supported on
last values at least $j-1$. Block triangularity of the inverse basis
matrix gives the same restriction on its $A$ indices. Hence (G) expresses
$A^{(j)}$ in $A^{(j-1)}$ by a nonnegative unitriangular matrix.
The product of these matrices is the identity by equality of the
endpoints. Every strict entry in a factor is bounded above by the
corresponding entry of the product, so every factor is the identity.
\end{proof}

We now induct from $n=1,2$, where Lemma~\ref{fixed} settles the assertion.
If $t=s_i$ with $i\le n-2$, Lemma~\ref{transport} would move a nonzero
entry of $H_t$ into a single diagonal coset block, contradicting
Lemma~\ref{cosets} and \eqref{kl}. For $t=s_{n-1}$ apply the same argument
to the basis $\widetilde A_x=w_0 A_{w_0xw_0}w_0$. This preserves all
hypotheses and replaces $s_{n-1}$ by $s_1$. Thus $H_t=0$ for every $t$.
The right off-diagonal graph is therefore also bipartite, with length parity as its two-colouring. The two-sided theorem of Pylyavskyy applies, completing the induction. Inversion interchanges the left and right hypotheses, proving Theorem~\ref{main}(3) for either side.

\begin{example}
For the parabolic fixing the last position in $\Sym_4$, the four shortest representatives in the order used in Lemma~\ref{cosets} are
\[
 1234,quad1243,quad1342,quad2341 .
\]
The successive left generators $s_3,s_2,s_1$ move the last value from $4$ down to $1$. This is the four-block instance of the chain of nonnegative transition matrices in the proof.
\end{example}

\section{The coefficient identities}\label{recurrence}

The two explicit constructions use only the coefficient lists recorded in their proofs. Here is a common recurrence for those identities. Let $y=s_{i_1}\cdots s_{i_d}$ be a reduced word, and put $q=t^{-2}$ as above. In the standard-basis expansion of $\underline H_{s_{i_1}}\cdots\underline H_{s_{i_m}}$, normalize the coefficient at $x$ as $t^{m-\ell(x)}p_x(q)$. Start with $p_e=1$. A next letter $s$ adds $q^{[xs<x]}p_x$ at each of $x$ and $xs$ in the next array. This follows from
\[
H_x\underline H_s=H_{xs}+tH_x \quad(xs>x),\qquad
H_x\underline H_s=H_{xs}+t^{-1}H_x\quad(xs<x).
\]
To pass from the product to $\underline H_y$, process its lower rows in decreasing length. At a row $u$ of defect $D=\ell(y)-\ell(u)$, remove its nonpositive $t$-powers together with their bar partners. More explicitly, if $p_j=[q^j]p_u$, form
\[
 f_u(q)=\mathbf1_{2\mid D}\,p_{D/2}q^{D/2}
       +\sum_{2j>D}p_j(q^j+q^{D-j}).
\]
Subtract $t^D f_u(t^{-2})\underline H_u$ from the product. In normalized coordinates this replaces $p_x$ by $p_x-f_uP_{x,u}$ for each $x\le u$. All the needed $P_{x,u}$ depend on shorter upper indices. The product is bar invariant, and after these subtractions its lower rows are in $t\mathbb Z[t]$, so uniqueness of the KL basis gives precisely $P_{x,y}=p_x$. At $t=1$, the subtracted coefficient of $C_u$ is $f_u(1)$.

For clarity, the reduced words in the coefficient table below are specified by a single convention: repeatedly strip the leftmost right descent, and reverse the list obtained. The entries of a row are the coefficients in increasing order. For the first three rows only entries in the interval $[x,y]$ are needed in the triangular subtractions.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Lower index & Upper index & Final row \\
\midrule
$v$ & $w$ & $1,19,142,506,874,745,292,23$ \\
$s_3v$ & $ws_6$ & $1,13,67,149,140,49,5$ \\
$vs_3$ & $ws_6$ & $1,13,67,149,140,49,5$ \\
$b$ & $p$ & $1,2,1$ \\
$b$ & $a$ & $1,8,15,8$ \\
\bottomrule
\end{tabular}
\end{center}
One can restrict the initial word recurrence to those rows as well: for a required output cutoff $v_0$ and next letter $s$, the input cutoff is $\min(v_0,v_0s)$. The lifting property gives the equivalence between $x\ge\min(v_0,v_0s)$ and at least one of $x,xs$ being at least $v_0$, so the discarded rows cannot affect a retained row. Triangular subtractions can only move downwards in Bruhat order.

In the last row the product has row $1+8q+15q^2+8q^3+q^4$ before subtraction. The only nonzero $f_u$ for $b\le u<a$ is $f_b=q^4$, giving $[C_b]D_a=1$. For comparison, on the simple word $s_1s_2s_1$ the same rule subtracts $\underline H_{s_1}$: the row at $s_1$ in the product is $t^2+1$, and the constant $1$ is the term that must be removed. This is the generic form of the identity in the example preceding the two-block construction.

\end{document}